\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,booktabs,xcolor,tikz,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[bookmarksnumbered,colorlinks]{hyperref}
\definecolor{ink}{HTML}{143556}
\definecolor{teal}{HTML}{006455}
\hypersetup{linkcolor=ink,citecolor=teal,urlcolor=teal,pdftitle={Coloring
Rectangles},pdfauthor={Aniket Basu Roy}}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\arr}[1]{\mathrel{\mathop{\longrightarrow}\limits^{#1}}}
\newcommand{\n}{\mathsf n}
\newcommand{\eps}{\varepsilon}
\newcommand{\ff}{\gamma}
\newcommand{\chif}{\chi_{\mathrm f}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{\nolinkurl{hexagon:#1}}}
\newcommand{\axref}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\newcommand{\LP}{\operatorname{LP}}
\newcommand{\OPT}{\operatorname{OPT}}
\title{\vspace{-2em}\LARGE\bfseries Coloring Rectangles}
\author{Aniket Basu Roy\\[3pt]
\small Department of Computer Science and Information Systems\\
\small BITS Pilani, K K Birla Goa Campus}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Let $\omega$ be the clique number of the intersection graph of $n\ge1$
axis-parallel rectangles. Gajjala, Khan, Raman, and Ray gave a
deterministic polynomial-time algorithm using $O(\omega)$ colors.
We prove that the fractional chromatic number satisfies
$\chif\le(18+12\sqrt2)\omega<35\omega$. The same constant bounds the
integrality gap of the clique relaxation for maximum-weight rectangle
packing. The proof assigns rates to rectangles so that every horizontal
slice receives sufficient service. First-Fit coloring of intervals
bounds the duration of the resulting schedule. A deterministic
polynomial-time algorithm computes a fractional coloring of cost below
$47\omega$. Both fractional colorings use at most $n(n+1)$ weighted
independent sets.
For ordinary coloring we refine the dyadic assignment of Gajjala et al.\
and obtain a deterministic polynomial-time algorithm using fewer than
$9973\omega$ colors. We also give a rounding algorithm parameterized by
the approximation ratio for maximum-weight independent set of rectangles.
With the packing algorithm of Gajjala et al., it uses
$(8.2981+\eps)\chif+O_\eps(\log(2n))$ colors for each fixed $\eps>0$.
A separate algorithm uses fewer than $55\chif+960\log n$ colors.
\end{abstract}

\section{Introduction}

We work with the intersection graph $G$ of a finite indexed family $\F$ of
$n\ge1$ nonempty closed axis-parallel rectangles. Its vertices are the members,
and edges correspond to nonempty intersection, including boundary contact.
We allow repeated rectangles and zero side lengths. 
Two rectangles can meet at a corner, one can contain the other, or they
can cross without either containing a corner of the other. 

The algorithms take a
geometric representation with rational coordinates. Write $\omega$ for the
clique number, $\chi$ for the chromatic number, and $\chif$ for the fractional
chromatic number. A fractional coloring assigns nonnegative weights to
independent sets, of total weight at least one at each vertex. Its cost is
the sum of all weights, minimized in $\chif$. In particular
$\omega\le\chif\le\chi$. Put
\[
 \ff=3+2\sqrt2,\qquad K=8\ff .
\]
\begin{theorem}[Fractional coloring]\label{thm:frac}
Every such family admits a rational fractional coloring of cost at
most $6\ff\omega$. In particular, $\chif\le 6\ff\omega$.
A deterministic polynomial-time algorithm computes a rational fractional
coloring of cost at most $K\omega$. Both colorings can be chosen with
at most $n(n+1)$ weighted independent sets and total weight exactly
one at each rectangle.
\end{theorem}
\begin{theorem}[Ordinary coloring]\label{thm:main}
A deterministic polynomial-time algorithm produces a proper coloring
of $\F$ using at most
$\left\lfloor\frac{59\,468\,570}{5963}\,\omega\right\rfloor<9973\omega$ colors.
\end{theorem}
The exponent in the running time is large. Our objective is to quantify the
coefficient of $\omega$, and we make no claim of practical efficiency.

Our next result converts a weighted packing guarantee into a bound on
the number of colors. Throughout, $\log$ denotes the natural logarithm.

\begin{theorem}[Rounding with a packing oracle]\label{thm:round}
Fix $2<\rho<8\ff$, where $\ff=3+2\sqrt2$. Suppose there is a
deterministic polynomial-time $\rho$-approximation for maximum-weight
independent set of axis-parallel rectangles. Then, for every fixed
$\eps>0$, a deterministic polynomial-time algorithm properly colors
$\F$ with at most
\[
 \left[\rho\left(1+\log\frac{8\ff}{\rho}\right)+\eps\right]\chif
 +O_{\rho,\eps}(\log(2n))
\]
colors.
\end{theorem}

Gajjala, Khan, Raman, and Ray~\cite[Theorem~1]{GKRR} give such a packing
algorithm for every fixed $\rho>2$. Taking $\rho$ close to two yields
Corollary~\ref{cor:round-limit} (Section~\ref{sec:round-ratio}).
A separate analysis with $\rho=2.01$ gives the explicit additive
term in Corollary~\ref{cor:round-explicit} (Section~\ref{sec:round-explicit}).

\begin{corollary}\label{cor:round-limit}
For every fixed $\eps>0$, a deterministic polynomial-time algorithm
properly colors $\F$ with at most
\[
 \bigl(2+2\log(4\ff)+\eps\bigr)\chif+O_\eps(\log(2n))
\]
colors, where $2+2\log(4\ff)=8.298083\ldots$.
\end{corollary}

\begin{corollary}\label{cor:round-explicit}
A deterministic polynomial-time algorithm properly colors $\F$ with
fewer than $55\chif+960\log n$ colors.
\end{corollary}

When $\omega\ge22\log n$, Corollary~\ref{cor:round-explicit} gives
an approximation factor below $99$, since $\omega\le\chif\le\chi$ and
$55+960/22<99$. Neither corollary gives a uniform factor below $100$.
One can run all the algorithms and return the shortest coloring.

\subsection{Prior work and comparison}
Asplund and Gr\"unbaum~\cite[Theorems 1 and 2]{AG} proved a quadratic
upper bound and determined the maximum chromatic number at clique
number two to be six. As surveyed in~\cite[\S1]{CW},
Hendler~\cite{Hen} improved the quadratic coefficient, Kostochka~\cite{Ko}
gave examples with $\chi=3\omega$, and Chalermsook~\cite{Chal} obtained
an $O(\omega\log\omega)$ bound in the absence of containments.
Chalermsook and Walczak~\cite[Theorem 1]{CW} gave the first asymptotic
improvement for arbitrary families, a polynomial-time
$O(\omega\log\omega)$ coloring for $\omega\ge2$.

Zerbib's preprint on piercing~\cite[Lemmas 6 and 7]{Z} introduced the
labels and marks underlying the later coloring method of Gajjala et al.\
(GKRR)~\cite{GKRR}. The latter authors already prove linear dependence
on $\omega$ in deterministic polynomial time~\cite[Theorem 2]{GKRR}.
Their Theorem~3 and Corollary~7 also give a constant bound for the
clique relaxation of weighted packing and hence a linear fractional
coloring bound. The first version, by Gajjala, Raman, and Ray~\cite[Theorem 3 and
Corollary 33]{GRR}, gave the explicit factor $2^{18}$ for weighted packing and
fractional coloring. Our contribution concerns the constants and the methods of
obtaining them. Our ordinary coloring argument uses their
assignment of a dyadic interval to each rectangle and their way of
postponing a rectangle inside many earlier containers. We record the
exact changes at the start of Section~\ref{sec:dyadic}.

The fractional argument instead uses an interval coloring theorem of
Faghfoor Maghrebi~\cite[Theorem 1.1]{M}. We include its proof in
Section~\ref{sec:ff}. The link between fractional coloring and the
clique relaxation is due to Chalermsook and Vaz~\cite[Theorem 1.1]{CV}.
Keller and Zerbib~\cite[Proposition 2.1 and Lemma 2.4]{KZ} give the
explicit factor $1361/3$ for unweighted fractional packing versus packing.
Following the examples of Ajwani et al.~\cite{Ajwani} and Bal~\cite{Bal},
the anonymous preprint~\cite[Theorem~2]{Anon} and
Keller~\cite[proof of Theorem~1, pp.~6--7]{Keller} give constructions
with unweighted gap at least $9/2-o(1)$. Wu and Yao~\cite[\S7]{WY}
observed that replication gives the same lower bound on the ratio of
chromatic number to clique number. We include the argument for both
ordinary and fractional coloring in Section~\ref{sec:gap}.

Jansen~\cite{Jansen} transfers weighted independent set approximations
to fractional coloring. Section~\ref{sec:ordinaryround} uses weighted packing
to select color classes and control residual clique sizes.
G\'alvez et al.~\cite{Galvez} give a $(2+\eps)$-approximation for unit
weights. Kisfaludi-Bak~\cite[Theorem~1.1]{KB} reports a deterministic
PTAS for weighted packing (work in progress).
GKRR's bound suffices for Corollaries~\ref{cor:round-limit}
and~\ref{cor:round-explicit}. Theorems~\ref{thm:frac} and~\ref{thm:main}
use no packing oracle.

\subsection{Geometric conventions}
Write $R=X_R\times Y_R$. Pairwise intersecting intervals share a point,
so every clique has a common point. Thus $\omega$ equals maximum depth.
It suffices to test the at most $n^2$ points formed from a left endpoint
and a bottom endpoint, by taking the two maxima in any clique. For graph
questions we replace all endpoints on each axis by consecutive distinct
ranks in sorted order, putting starts before ends at a tie and breaking
remaining ties by index. This preserves the intersection graph. Claims
about individual slices will concern the representation in use.

Say an interval \emph{spans} another if it extends strictly past both ends.
In ranked coordinates let $H\prec R$ when $X_R$ spans $X_H$ and $Y_H$
spans $Y_R$. Such a pair crosses properly, with $H$ the vertical member.
This is a strict partial order. Every other intersecting pair has at least
two corner incidences, where an incidence counts a corner of one rectangle
contained in the other. Indeed if containment occurs in either projection,
the other projection supplies the requisite endpoints unless the pair
crosses properly. If neither projection is nested, each rectangle contributes
one corner.

\section{Intervals and simultaneous coverage}\label{sec:ff}
Call a proper coloring with colors $1,\ldots,m$ a \emph{Grundy coloring}
if the last color occurs and every interval of color $j$ meets an interval
of each smaller color. This is precisely the condition for First-Fit to
produce the specified colors in order of increasing color.

\begin{lemma}[Faghfoor Maghrebi~{\cite[Theorem 1.1]{M}}]\label{fflemma}
Every Grundy coloring of a nonempty finite family of closed bounded
intervals of depth $w$ has $m\le1+\ff(w-1)$.
\end{lemma}
\begin{proof}
We give a variant of the credit argument of~\cite[\S\S4--5]{M}, using
distance to the nearest covered position. The survival argument goes back
to Pemmaraju, Raman, and Varadarajan~\cite[Lemma 4.2]{PRV} and
Narayanaswamy and Subhash Babu~\cite[Lemma 1]{FF}.

Use the ordered list of distinct left endpoints. Two intersecting intervals
share a list entry. Keep initially just those entries covered by color one,
each with zero credit. Fix $0<q<1$. At step $h=2,\ldots,m$, measure
distances in the current list, so consecutive entries have distance one.
Increase the credit of every entry covered by color $h$ by one. For an
uncovered entry at distance $d\ge1$ from the nearest covered entry, add
\[
 f(d)=-\frac{q(1-q^{d-1})}{1-q}.
\]
Apply all updates simultaneously and delete entries of negative credit.

After step $h$ every interval of color at least $h$ contains a surviving
entry. For $h=1$ this follows from the common left endpoint property.
Inductively, consider such an interval $I$ and an intersecting interval
$J$ of color $h$, possibly $I$ itself. Each already contains a live entry,
so the update is defined. Closest live entries in $I$ and $J$ coincide or
are consecutive, since their union is an interval. The one in $I$ gains
one or has distance one and gains zero. This proves the claim.

Let $v=q+q^{-1}$ and track at a surviving position the potential $v$ times
its credit minus the credits of its two current neighbors. Missing neighbors
contribute zero. A deleted neighbor has negative provisional credit, so
using its replacement can only decrease the potential. At a covered position
the increase is at most $v$, since its neighbors have nonnegative increments.
At distance one it is at most $-1+q$, since one neighbor gains one and
the other gains at least $-q$. At distance $d\ge2$ a neighbor is at
distance $d-1$ and the other, if present, at most $d+1$. Since $f$ is
decreasing, the increase is at most
\[
 v f(d)-f(d-1)-f(d+1)=q-1.
\]
Choose a final entry of maximum credit. Its potential started at zero and
ends nonnegative because $v\ge2$. It is covered in at most $w-1$ steps
after initialization. Thus $(1-q)(m-1)\le(1+1/q)(w-1)$, and $q=\sqrt2-1$ gives the claim.
\end{proof}

For $R=X_R\times Y_R$ and $y\in Y_R$, let
$L_R(y)=X_R\times\{y\}$ be the horizontal slice of $R$ at height $y$.
We now use the interval bound to control the duration of a fractional
assignment. Each rectangle contributes to the coverage of its own slices.

\begin{lemma}[Duration of a schedule]\label{duration}
Give each rectangle one unit of demand. In each phase $i$, use constant
nonnegative rational rates $x_{Ri}$ supported on the unfinished rectangles.
For every slice $L$ of an unfinished member assume
\[
 \sum_{R:R\cap L\ne\varnothing}x_{Ri}\ge1.
\]
A rectangle receives service at its assigned rate. End the phase
as soon as a positive-rate member has received one unit in total,
and recompute rates for the remaining members. The total duration is
at most $\ff\omega$.
\end{lemma}
\begin{proof}
Let $d_R$ denote the residual demand of an unfinished rectangle at the
start of phase~$i$. The slice condition guarantees a positive rate, so
\[
 \Delta_i=\min_{R:\,x_{Ri}>0} d_R/x_{Ri}
\]
is positive and rational. Updating $d_R$ to $d_R-\Delta_i x_{Ri}$
leaves all demands nonnegative and finishes at least one member.
There are at most $n$ phases, and $\sum_i\Delta_i x_{Ri}=1$ for each $R$.
Fix a height through a member served in the last phase. Choose an integer $M$ making $a_i=M\Delta_i$ and $a_ix_{Ri}$
integers for all $i,R$. At that height create $a_ix_{Ri}$ copies of each
active horizontal interval in phase $i$. Every unfinished interval at
that height meets at least $a_i$ copies in this phase.

We need a polychromatic labeling of intervals. Equivalently, represent
$[l,r]$ by $(l,r)$ and query it by a quadrant $l\le v$, $r\ge u$.
For any finite multiset of intervals and positive integer $a$, one can
label the copies with $a$ labels so that each query interval meeting at
least $a$ copies meets all labels. Process by left endpoint, choosing
a label with smallest maximum right endpoint so far, with unused labels
first. For a query $[u,v]$ inspect the prefix of left endpoints at most
$v$. Until all labels have a right endpoint at least $u$, each new
interval with right endpoint at least $u$ supplies another such label.
This proves the assertion.

Use $a_i$ new labels in phase $i$, ordered by phase. For each label
replace its intervals by the connected components of their union.
Every component meets every earlier label, including those earlier in
its own phase, because a constituent interval belonged to an unfinished
member at each of the relevant times. Every label occurs by the choice
of height. Components of the same label are disjoint. This gives a
Grundy coloring. Each rectangle crossing the fixed height has exactly
$M$ copies overall and merging can only decrease depth.
Lemma~\ref{fflemma} yields $M\sum_i\Delta_i\le\ff M\omega$.
\end{proof}

\section{Fractional coloring and the clique relaxation}\label{sec:frac}
We first choose rates for which every rectangle of positive rate has a
tight slice. This property yields a palette of total weight six per unit
of time. For the polynomial-time construction a linear program assigns
positive rates only to minimal members of the crossing order and bounds
the total rate at each point by two. A palette of weight eight then suffices.

\subsection{A fractional choice that meets every horizontal slice}\label{sec:tight}
In a nonempty subfamily $\mathcal A$, there are rational numbers $0\le x_R\le1$ such that
\begin{equation}\label{cover}
 \sum_{S\in\mathcal A:\,S\cap L_R(y)\ne\varnothing}x_S\ge1
 \quad (R\in\mathcal A,\ y\in Y_R).
\end{equation}
For each $R$ of positive weight, equality holds at some $y_R\in Y_R$. Indeed take a
fixed point of the continuous cube map
\[
 x\longmapsto \left(\max\left\{0,\ \max_{y\in Y_R}
   \left(1-\sum_{S\ne R:\, S\cap L_R(y)\ne\varnothing} x_S\right)\right\}\right)_{R\in\mathcal A}.
\]
Each maximum involves only finitely many distinct sums, by the endpoints and the
intervening gaps. Brouwer's theorem applies. Fixing an attaining branch at every
coordinate gives a nonempty rational polytope of fixed points by imposing the branch
equalities and the inequalities against every other branch. A rational solution
therefore exists. Since $R$ meets each of its own slices, the fixed-point
equation implies \eqref{cover}. If $x_R>0$, a maximizing height gives
equality. Appendix~\ref{app:finite} gives the finite argument used in
the Lean formalization.

At a point $p$ the total rate of rectangles containing $p$ is at most two.
Split the positive terms according as $y_R\ge p_y$ or $y_R<p_y$. In a nonempty group
choose $R$ with its mark height $y_R$ nearest $p_y$. Each group member
contains $(p_x,y_R)$, so tightness for $R$ bounds the group mass by one.
See Figure~\ref{fig:marks}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.91cm,y=0.76cm,font=\small]
\draw[ink,thick] (-3.4,-.64) rectangle (1.75,1.38);
\draw[ink,thick] (-1.45,-.36) rectangle (3.3,1.92);
\draw[teal,thick] (-2.6,-1.48) rectangle (2.40,.43);
\draw[teal,thick] (-.92,-2.02) rectangle (3.66,.21);
\draw[ink,very thick] (-3.4,.91) -- (1.75,.91) node[right] {$y_R$};
\draw[ink,very thick] (-1.45,1.63) -- (3.3,1.63);
\draw[teal,very thick] (-2.6,-1.08) -- (2.4,-1.08) node[right] {$y_S$};
\draw[teal,very thick] (-.92,-1.78) -- (3.66,-1.78);
\draw[black,densely dotted] (0,-2.2) -- (0,2.1);
\fill (0,0) circle(2pt) node[left] {$p$};
\fill[ink] (0,.91) circle(2.4pt);
\fill[teal] (0,-1.08) circle(2.4pt);
\end{tikzpicture}
\caption{Four rectangles through $p$, with their marked slices in bold.
Only the rectangles through $p$ are shown. Each group shares the marked
point on the slice nearest to $p$ on its side.}\label{fig:marks}
\end{figure}

\begin{lemma}[Coloring one set of rates]\label{rates}
Let $x$ satisfy \eqref{cover} with a tight slice at each positive member. For a positive
integer $D$ with all $Dx_R$ integral, the family of $Dx_R$ identical copies per
rectangle can be properly colored with at most $6D-1$ colors.
\end{lemma}
\begin{proof}
Use $y_R$ as a mark height on every copy. Work in any induced subgraph of $m>0$ copies.
Each copy has at most $D-1$ other copies meeting its marked horizontal segment. The
edges touching a mark in at least one direction thus number at most $(D-1)m$.

On a remaining edge neither vertical projection contains the other, since containment
would touch a mark. The edge has at least two corner incidences, counted with
multiplicity. Indeed each vertical interval has an endpoint in the other. Together the
two horizontal intervals have at least two endpoints in the opposite interval, and each
such endpoint supplies a corner.

At a corner $p$ of $R$, all remaining neighbors covering $p$ have their marks strictly
on the opposite side of $p_y$ from $y_R$. If both marks were weakly on the same side,
the closer height to $p_y$ would be in the other vertical interval, giving a mark touch.
Among those neighbors choose one with mark closest to $p_y$. Its mark segment meets all
of them at abscissa $p_x$, so there are at most $D$ by \eqref{cover} with equality at
that mark. Thus at most $4Dm/2$ edges remain. The average degree is at most $6D-2$ in
every induced subgraph, proving the claim by deletion and reverse greedy coloring.
\end{proof}

\sub{From a neighborhood bound to a fractional coloring.}
Write $N_U[R]$ for the closed neighborhood of $R$ in $U$, including $R$.
Suppose that for every nonempty subfamily $U$ of the positive-rate
rectangles there is an $R\in U$ with
\[
 \sum_{S\in N_U[R]}x_S\le b .
\]
Delete such a rectangle repeatedly, and reinsert the rectangles in reverse
order. Give each $R$ a subset of $[0,b)$ of length $x_R$, disjoint from
the portions already assigned to its neighbors. The assigned neighbors
occupy at most $b-x_R$ when $R$ is reinserted. Partition $[0,b)$ at all
endpoints used so far. Take the free half-open subintervals in order
until the desired length is reached, splitting only the last one if
necessary. Each reinsertion adds at most one endpoint. The final partition
therefore gives at most $n+1$ independent sets, each weighted by the
length of its subinterval. Their total weight is $b$, and they give
each $R$ exactly $x_R$. Rational $b$ and rates give rational weights.

\sub{Proof of the existential bound.}
In each phase of Lemma~\ref{duration}, choose tight rates as above
and let $D$ be a common positive integer denominator for that phase.
For any nonempty $U$ as above, take the induced
subgraph on all $Dx_R$ copies of each $R\in U$ in Lemma~\ref{rates}.
The degree bound in its proof gives a copy of some $R$ with at most
$6D-2$ neighbors. Its closed neighborhood has size
$D\sum_{S\in N_U[R]}x_S$, so $b=6$ suffices.
Multiply the class weights in phase~$i$ by $\Delta_i$. Each rectangle
receives one unit in total. At most $n$ phases give at most $n(n+1)$
classes of total cost $6\sum_i\Delta_i\le6\ff\omega$.

\subsection{Computing a fractional coloring}
Rank the endpoints and consider the minimal members of the crossing
order $\prec$ in the current family $\mathcal A$. Use a variable
$x_R\in[0,1]$ for each original index, fixing it to zero unless $R$
is minimal in $\mathcal A$. Impose \eqref{cover} for all members of
$\mathcal A$ and bound the total rate through every point by two.

It suffices to check the $n^2$ point cliques from the introduction.
For a slice of $R$, test its bottom height and the heights immediately
above each top endpoint $t$ in $[\min Y_R,\max Y_R)$. At the latter
test a rectangle $S$ contributes precisely when $X_S$ meets $X_R$
and $\min Y_S\le t<\max Y_S$. This is the set met by a slice
sufficiently close to $t$ from above. Between consecutive tests, new
bottom endpoints can only increase coverage, and a closed rectangle
still contributes at its top. Thus there are at most $n(n+1)$ slice
constraints. Each request for feasible rates has at most $2n^2+4n$
rows, including variable bounds and zero equations.

For feasibility, choose tight rates on the minimal members alone. The
point-load bound follows from the marked slices as above. For each current
$R$ there is a minimal $H$ equal to $R$ or satisfying $H\prec R$.
Then $L_H(y)\subseteq L_R(y)$ for every $y\in Y_R$. Thus the rates on minimal members
cover all required slices.

For any nonempty positive-rate subfamily $U$, we have
\[
 \sum_{R\in U}x_R\sum_{S\in N_U[R]}x_S
 \le \sum_{R\in U}x_R^2 + \sum_{R\in U}4x_R(2-x_R)
 \le8\sum_{R\in U}x_R .
\]
Every edge contributes $2x_Rx_S$ on the left. It gives at least two corner incidences
since $U$ is crossing-free, and the weight at a corner besides its owner is at most
$2-x_R$. Hence some closed neighborhood has mass at most eight.
Apply the preceding construction with $b=8$. Scaling the class weights
by the phase lengths gives at most $n(n+1)$ classes and total cost
$8\sum_i\Delta_i\le8\ff\omega$.

\sub{Running time and encoding.}
There are at most $n$ requests for feasible rates, one per phase.
To answer each request, use at most $n$ rational linear optimizations
in deterministic polynomial time~\cite[Theorem~13.4]{Schrijver}.
Minimize the coordinates in order, fixing each to its optimum before
the next minimization. The row count above is for the original request,
before these extra equalities. The final face is a single vertex of
the original bounded polytope, so its coordinates also bound the encoding
length of the added right-hand sides.

A nonsingular system of $n$ tight rows of the original request determines
this vertex. Its matrix has entries of absolute value at most one and its
right-hand side is integral. By Cramer's rule the absolute determinant
$D$ is a common denominator, with $1\le D\le n!\le 2^{n^2}$.
All partition lengths are multiples of $1/D$.

Suppose the old demands and previously recorded weights have common
denominator $Q$. If $B$ finishes first, then
$\Delta_i=d_B/x_B$. The integer $Q(Dx_B)$ clears the new demands, the
phase length, and all scaled class weights, as well as the old weights.
Since $1\le Dx_B\le D$, starting from $Q=1$ gives a final common
denominator at most $2^{n^3}$. Each scaled weight is at most
$8\Delta_i\le8D$, so the numerators have polynomial bit length as well.
All remaining steps use polynomially many rational operations and
comparisons. The interval copies in Lemma~\ref{duration} are needed only
for the analysis. This proves Theorem~\ref{thm:frac}.

\subsection{Packing and a lower bound for coloring}\label{sec:gap}
For rectangle weights $c_R\ge0$, let $\OPT(c)$ be the maximum weight
of a pairwise disjoint subfamily, and let
\[
 \LP(c)=\max\left\{\sum_R c_R u_R : u\ge0,\quad
              \sum_{R\ni p}u_R\le1\quad(p\in\mathbb R^2)\right\}.
\]
These point constraints for filled closed rectangles are equivalent to
the clique constraints, by the common-point property.
We give the replication argument explicitly, following the general
connection in~\cite{CV}.

\begin{corollary}\label{packing}
For every $c\ge0$ we have $\LP(c)\le6\ff\,\OPT(c)$.
\end{corollary}
\begin{proof}
Take a rational optimal vertex $u$, which exists since there are
finitely many different constraints with integer coefficients. Replace
$R$ by $Du_R$ copies for a common denominator $D$. For a nonempty
replication the depth is at most $D$, hence the cost of a fractional
coloring is at most $6\ff D$. Each color class has weight at most
$\OPT(c)$ with the original weight on every copy. Summing over classes
gives $D\LP(c)\le6\ff D\,\OPT(c)$. Empty replication is immediate.
\end{proof}

\sub{The lower bound by replication.}
For unit weights let $\alpha=\OPT(\mathbf 1)$. This is the packing number
$\nu$ in~\cite{Anon,Keller,WY}. As observed by Wu and Yao~\cite[\S7]{WY},
a lower bound on $\LP(\mathbf 1)/\alpha$ transfers to coloring.
The same replication
produces a graph $G'$ with $D\LP(\mathbf 1)$ vertices and independence
number at most $\alpha$. Any fractional coloring costs at least the
number of vertices divided by the independence number. Hence
\[
 \frac{\chi(G')}{\omega(G')}\ \ge\
 \frac{\chif(G')}{\omega(G')}\ \ge\ \frac{\LP(\mathbf 1)}{\alpha}.
\]
For every sufficiently large integer $k$, the anonymous
preprint~\cite[Theorem~2]{Anon} constructs a family of positive-area
rectangles with $\alpha=k$ and fractional piercing number at least
$(9/2-o(1))k$. This fractional parameter equals $\LP(\mathbf 1)$
by the duality argument below. In the proof of Theorem~1,
Keller~\cite[\S2, pp.~6--7]{Keller} constructs families with
$\alpha\le p-1$ and a feasible fractional packing of weight at least
$(9/2-o(1))p$. Either construction yields ratios at least $9/2-o(1)$
for both kinds of coloring. Ranking the endpoints makes the copies
geometrically distinct while preserving the graph. These examples bound
the coefficient relative to clique number and give no approximation
hardness for minimizing the number of colors.

\sub{An algorithmic version of the packing inequality.}
The polynomial replication of~\cite[Theorem 1.1]{CV} also applies here.
For fixed rational $\delta>0$ we can find an independent set of
weight at least $\LP(c)/(K+\delta)$ in polynomial time for rational $c$.
Compute an optimal $u$ and make $\lfloor D u_R\rfloor$ copies with
$D=\lceil n(K+\delta)/\delta\rceil$. Since $c_R\le\LP(c)$, the
total weight of the copies is at least $(D-n)\LP(c)$. If $\LP(c)=0$
the empty set suffices. Otherwise the replication is nonempty. Applying
the algorithm of Theorem~\ref{thm:frac} and returning the heaviest class
gives weight at least $(D-n)\LP(c)/(KD)\ge\LP(c)/(K+\delta)$.
Here $D$ is polynomial in $n$, whereas the exact denominator in the
proof of Corollary~\ref{packing} could be exponentially large.

\sub{Relation to piercing.}
Let $\tau$ be the minimum number of arbitrary points of the plane
meeting all the closed rectangles, and let $\tau^*$ be the minimum
total nonnegative point weight giving each rectangle weight at least one.
Moving a point to the maximum left and bottom coordinates of the members
it meets preserves all those incidences. Thus both problems reduce to
the finite grid from the introduction. Linear programming duality gives
$\tau^*=\LP(\mathbf1)$, and Corollary~\ref{packing} gives
$\tau^*\le6\ff\alpha$. If one also uses the preprint estimate
$\tau\le34.1\tau^*$ of Keller and Zerbib~\cite[\S2.5, p.~17]{KZ},
we obtain
\[
 \tau\le 34.1\cdot 6\ff\,\alpha<1193\alpha
\]
for nonempty families. The anonymous preprint~\cite[Theorem~3]{Anon}
also gives $\tau\le38\tau^*$ with a randomized construction in expected
polynomial time for rational input. Govindarajan and
Sreesankar~\cite[Theorems~1.2 and~1.3]{GS} give randomized and
deterministic algorithms for piercing. These comparisons concern
arbitrary piercing points and filled rectangles. The coloring proofs
do not use a piercing bound.

\section{A dyadic assignment for ordinary coloring}\label{sec:dyadic}
We now prove Theorem~\ref{thm:main}. A round assigns each rectangle
$R$ an interval $I_R$ of $s_R$ consecutive unit slots. It suffices
to control two quantities. First, the depth of rectangles assigned
within any dyadic interval $J$ must be at most $C|J|$.
Second, we distribute one unit for each relevant edge with overlapping
assignments between its endpoints so that $R$ receives at most $A s_R$.
A containment exception will be handled by postponement.
Section~\ref{sec:split} converts these bounds into a coloring.

This is the framework of GKRR~\cite[Lemma 5 and \S\S4--6]{GKRR}.
The label search and the use of two marks follow
Zerbib~\cite[Lemmas 6--7]{Z} and GKRR~\cite[Lemmas 9 and 12]{GKRR}.
Here both directions use a common range of $\omega$ slots.
We shift a cell by twice its own length, with a sign chosen by the
assignment rule. The test for increasing the scale is asymmetric in the
two directions and distinguishes sources already promoted in the matching
direction. We also use the extra failed test at the current scale when the
target survives it. Finally, overlapping label cells are counted by their
union. These choices give $C=96$ and $A=3698.6$. We use the same
graph partition at all scales and choose its accuracy as a function of
the tree height.

For comparison, one direct substitution in the proof of
\cite[Theorem 2]{GKRR} is as follows. Their Lemma~12 and the end of
their Section~6.5 allow $C=128$ and $A=2^{21}$. Set $B=2C$ and
$D=A+B$ in their Section~4.1. They use $64N$ slots for the least power
of four $N\ge\omega$, with $10D+1$ colors per slot and residual depth
at most $\omega/2$. Since $N<4\omega$, summing gives a coefficient
$512(10D+1)=10\,738\,729\,472$. This is our evaluation of those
parameter choices. Their theorem states an asymptotic bound.

\subsection{Labels and vertical crossings}
Throughout a round $\omega$ denotes the current depth, and we use the ranked
representation. A vertical proper crossing of $H$ over $T$ means $H\prec T$.
Exchange axes for horizontal proper crossings.

Let $N$ be the least power of two at least $\omega$. Scales are powers of two between
$1$ and $N$. Use half-open cells $[iW,(i+1)W)$ for all integers $i$. Write $C_W(z)$ for
the cell containing $z$ and $C_W(R)=C_W(\ell_R)$ once the label is fixed. Process
rectangles in nonincreasing height. At $z\in X_R$ put
\[
 D_R(z,u)=\#\{H:Y_H\text{ spans }Y_R,\ z\in X_H,\ \ell_H<u\}.
\]
These rectangles are taller. Starting at $[0,N)$, test the midpoint $m$ of each nonunit
cell. Go right when $D_R(z,m)\ge m$ and left otherwise. Write $q_R(z)$ for the final
left endpoint. Set $\ell_R=\max_{z\in X_R}q_R(z)$, attained at a witness $\xi_R$.
Finitely many projection endpoints and intervening gaps suffice for the maximum.

For every visited cell $[a,b)$,
\begin{equation}\label{visit}
 D_R(z,a)\ge a,\qquad D_R(z,b)< b.
\end{equation}
Indeed, the initial upper count is at most $\omega-1$ by including $R$ at the test
point, and every test preserves both inequalities. Thus $0\le\ell_R<\omega$. The search
visits the cell of its output at each scale. Increasing all counts weakly increases the
output, by the first differing decision. No monotonicity of $D_R(z,u)-u$ is assumed.

\begin{lemma}[Witness bound]\label{witness}
For a vertical proper crossing of $H$ over $T$,
$\ell_H<q_T(\xi_H)\le\ell_T$. If $C_W(H)=[a,a+W)$ and $C_W(T)=C_W(H)+jW$, then $j\ge0$
and at $z=\xi_H$ fewer than $(j+1)W$ rectangles $A$ satisfy
\[
 \ell_A\in C_W(H),\qquad z\in X_A,\qquad Y_A\text{ spans }Y_T.
\]
\end{lemma}
\begin{proof}
At $z=\xi_H$ every count for $T$ dominates the corresponding count for $H$. Equality of
the outputs at $r=\ell_H$ would give
$D_T(z,r+1)\ge D_H(z,r)+1\ge r+1$, using $H$ itself. This contradicts \eqref{visit}. If
$b$ is the right end of the $W$-cell visited for $T$, then $a+W\le b\le a+(j+1)W$. The
required count is
$D_T(z,a+W)-D_T(z,a)\le D_T(z,b)-D_H(z,a)<b-a$.
\end{proof}

\subsection{The first scale and two uses of witnesses}
At scale $W>1$, a rectangle $H$ passes if at some $p_H=(z_H,y_H)\in H$ at least $8W$
rectangles covering $p_H$ with labels in $C_W(H)$ meet the top side of $H$, and at least
$8W$ such rectangles meet the bottom. The same rectangle may contribute twice, once per
side. The test uses the entire family of this round. Take $r_H$ to be the largest
passing scale and fix a witnessing $p_H$ there. If none passes, set $r_H=1$ with
arbitrary $p_H\in H$. Mark the two ends of $X_H\times\{y_H\}$.

\begin{lemma}[Depth in a cell]\label{local}
In one $W$-cell the rectangles with $r_H<W$ have depth at most $16W$. Those with $r_H\le
W$ in one $W$-cell have depth at most $32W$.
\end{lemma}
\begin{proof}
The first statement is vacuous for $W=1$. If more than $16W$ such rectangles in one cell
contain a point, choose one outside the $8W$ highest tops and $8W$ lowest bottoms. At
that point the two sets witness a pass for the chosen rectangle. For the second
statement, $r_H\le W$ implies $r_H<2W$. Use the parent cell at $2W$, or the global bound
when $W=N$.
\end{proof}

At any scale $W$, fix a target $T$ and a source label cell $I=C_W(T)-jW$, with $j\ge0$.
In the next two bounds all sources cross $T$ properly in the vertical direction and have
label in $I$.

\begin{lemma}[Two witness counts]\label{extreme}
\begin{enumerate}[label=(\alph*)]
\item For any fixed $x$, at most $2(j+1)W$ of these sources have $x\in X_H$.
\item If $W>1$ and $0\le j\le3$, at most $2(j+1)W$ of these sources have $r_H=W$ and $y_H\notin Y_T$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), consider only the sources whose projections contain $x$. Among their witnesses
at or to the left of $x$ choose the closest to $x$, ignoring the side if empty. All
sources of this group contain that witness in projection. Use Lemma~\ref{witness}, then
use the closest witness on the other side for the remaining group.

For (b), form $E$ from the witnesses of \emph{all} vertical proper sources in the cell,
irrespective of their scale or marks. Assume it is nonempty, with extremes $u,v$. For a
counted $H$, if $X_H$ misses both, then $X_H\subset(u,v)$ because it contains $\xi_H$.
Suppose $y_H$ lies above $Y_T$. Each bottom-side supporter $A$ of $H$ spans $Y_T$
vertically, since it reaches from the bottom of $H$ to $y_H$. Also $X_A$ contains $z_H$
and a member of $E$. Indeed, if $X_A$ lies inside $X_T$, its own witness works.
Otherwise it reaches past $u$ or $v$ from $z_H$. Consequently every such $A$ covers in
projection one of the two nearest members of $E$ weakly flanking $z_H$.
Lemma~\ref{witness} bounds their total by strictly less than $2(j+1)W\le8W$, a
contradiction. Below $Y_T$ use the top supporters. Thus each $H$ covers $u$ or $v$ in
projection. Apply Lemma~\ref{witness} at these two witnesses directly.
\end{proof}

\subsection{One line of slots and a rule for increasing the scale}
Use $d=+$ for vertical and $d=-$ for horizontal, interpreted as $+1,-1$ in products.
Write $S\arr{d}T$ if the projection of $S$ on the $d$-axis spans that of $T$ and at
least one endpoint of the projection of $S$ on the other axis lies in the corresponding
projection of $T$. Call the other axis transverse. An arrow carries one unit for each
such transverse endpoint. Two units mean a proper crossing. With one unit, $S$ contains
one entire side of $T$.

Each $R$ will receive a scale $s_R\ge r_R$, a sign $\sigma_R$, and the interval
\begin{equation}\label{shift}
 I_R=C_{s_R}(R)+2\sigma_R s_R .
\end{equation}
This is an aligned dyadic node of $s_R$ unit slots. Once $S$ is assigned, omit its
vertical arrow to $T$ if $s_S=r_S$ and $y_S\in Y_T$. Then $T$ contains a mark of $S$.
Retain every other arrow.
Process $W=N,N/2,\ldots,1$. A rectangle is \emph{waiting at} $W$ if unassigned at its
start. It \emph{survives} $W$ if still unassigned after the decisions at $W$. For a
direction $d$ call an already assigned source $S$ matching if it was promoted with sign
$d$. Other sources include all base assignments. For a waiting $T$ count in $\n_W^d(T)$
the endpoint units of retained arrows $S\arr d T$ with
\begin{equation}\label{trigger}
 s_S\ge\begin{cases}4W & \text{matching},\\8W & \text{otherwise},\end{cases}
 \qquad I_S\supseteq C_W(T)-diW\quad\text{for some }i\in\{-1,0,\ldots,4\}.
\end{equation}
Count an endpoint once, even if several $i$ work. Take $\theta_+=172$ and
$\theta_-=375$. Decide simultaneously at each scale.
\begin{enumerate}
\item If $r_T=W$, assign $s_T=W$ and $\sigma_T=+$. Call this a base assignment.
\item Otherwise if $\n_W^d(T)\ge\theta_d W$ for some $d$, assign $s_T=W$ and
$\sigma_T=d$, preferring $+$ in a tie. Call this a promotion.
\item All others continue to wait.
\end{enumerate}
A waiting rectangle has $r_T\le W$. A promoted rectangle has $r_T<W$, and no promotion
occurs at scale one. In retrospect waiting at $W$ means $s_T\le W$.

\begin{lemma}[Palette and depth]\label{palette}
All $I_R$ lie in $[2,\omega+2)$. For every dyadic node $J$ of length $v$, the rectangles
with $I_R\subseteq J$ have depth at most $96v$.
\end{lemma}
\begin{proof}
For $s=s_R>1$ we show a margin of at least $s$ on both ends of $[0,\omega)$ for bases,
and at least $2s$ for promotions. For a base with cell $[a,a+s)$, take $8s$ supporters
through $p_R$ from one side test. At least $4s$ have witnesses on the same weak side of
$z_R$. At the closest such witness $\xi_H$ they all cover $(\xi_H,y_R)$. By
\eqref{visit} for $H$ there are at least $a$ further rectangles there with labels below
$a$. Hence $\omega\ge a+4s$ and the shifted cell ends at $a+3s\le\omega-s$. It starts at
least at $2s$. For a promotion take a supporter of size $U$. It has margins at least
$8s$ by induction, since it is promoted if $U=4s$. A cell of length $s$ inside its
interval moves by $d(i+2)s$ to give $I_R$, with displacement at most $6s$. This proves
the claim. For $s=1$ the slot starts at $\ell_R+2$, giving the common range.
For depth, $v\ge N$ is immediate. Otherwise write $J=[iv,(i+1)v)$. The rectangles with
$s_R=v$ have labels in cells $i-2$ for $+$ and $i+2$ for $-$. Their respective depths
are at most $32v$ and $16v$ by Lemma~\ref{local}, since every negative assignment is
promoted. For $s_R<v$ the shift is at most $v$, so labels lie in the three cells
$i-1,i,i+1$, each contributing at most $16v$. Sum the five bounds.
\end{proof}

\sub{Bookkeeping for unions of label cells.}
In a fixed dyadic unit of length let a bucket $(a,r)$ specify the aligned $2r$-cell
containing $a$, where $r$ is a power of two. Let $P(B)$ be 16 times the sum of the
lengths of the distinct maximal such cells in the list $B$. By Lemma~\ref{local}, $P(B)$
bounds the depth in these units. More precisely, a bucket $(a,r)$ allows all labels in
its cell and $r_H\le r$. The scale restriction attached to a smaller cell implies the
restriction attached to any larger cell containing it. Scales below one in original
units denote empty types if the allowed initial scale is below one. Above $N$ the global
depth suffices.

\subsection{Bounding the effect of promotions}
Fix $T$ waiting at $W>1$, with $t=\lfloor\ell_T/W\rfloor$. Put $b=1$ if it survives and
$b=0$ otherwise. Fix a direction $d$ and $0\le j\le4$. We bound the number of promoted
$R$ of sign $d$ at $W$ with $C_W(R)=C_W(T)-djW$ and a proper arrow $R\arr d T$. For each
such $R$ take its supporting endpoint units from \eqref{trigger}. Their union, with a
unit identified by the source and endpoint, has cardinality $M$. We will bound
$M/(\theta_d W)$ by $\beta$.

Every unit transfers to a retained arrow to $T$. Indeed, along the
direction $d$ the projection of $T$ lies strictly inside that of $R$,
and in the transverse direction the projection of $T$ contains that
of $R$. Hence the span and the transverse endpoint both transfer.
For $d=+$, a base source retained because $y_S\notin Y_R$ still
has $y_S\notin Y_T$. For $d=+$ each fixed endpoint serves at most $2(j+1)W$ intermediate
$R$ by Lemma~\ref{extreme}(a). For $d=-$ combine the endpoint ordinate with any abscissa
of $T$. Every intermediate $R$ covers this point, with $r_R<W$ in one label cell, so
there are at most $16W$ by Lemma~\ref{local}. Since each $R$ has at least $\theta_d W$
units, their number is at most
\begin{equation}\label{ratio}
 \beta W\,g_d(j),\qquad g_+(j)=2(j+1),\qquad g_-(j)=16.
\end{equation}

\sub{Larger supporters.}
Write
\[
 F_v(j)=\left\{\left\lfloor(t-d(j+i))/v\right\rfloor:-1\le i\le4,\ i\in\mathbb Z\right\}.
\]
A size $vW$ supporter has slot index in $F_v(j)$, since the offset
from $T$ to $R$ is $j$ and the test at $R$ adds the offset $i$.
Here the slot index is the left endpoint of the assigned interval
divided by its length. All matching sources of size at least $8W$ and all others of size
at least $16W$ qualify at $2W$ for $T$. Indeed $-1\le j+i\le8$, and the parent of the
translated $W$-cell is one of the cells in the window at $2W$. To see this, write
$t=2a+e$ for $0\le e\le1$. Its signed offset is $-d\lfloor(e-d(j+i))/2\rfloor$, between
$-1$ and $4$. Dyadic alignment puts the whole parent inside the supporting interval.
Since $T$ survived $2W$ their total is bounded by $2\theta_dW$. Ignore unavailable
scales throughout.

If $b=1$, first count all units in $\n_W^d(T)$ at cost $\theta_dW$. For the remaining
units use $E_v=F_v(j)\setminus F_v(0)$, and for $b=0$ use $E_v=F_v(j)$. When $b=1$ and
$E_8$ is empty, all supporters of size at least $8W$ were already counted, by nesting on
the $8W$ grid. Thus the normalized initial cost is
\[
 h=\begin{cases}2& b=0,\\ 1+2\mathbf 1_{E_8\ne\varnothing}&b=1.\end{cases}
\]
It remains to count matching supporters at $4W$ in slots $E_4$, and other supporters at
$8W$ in slots $E_8$. Figure~\ref{fig:window} illustrates the subtraction for $b=1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.62cm,y=.60cm,font=\small]
\foreach \p in {0,4,8,12,16}
  \draw[black!40,densely dotted] (\p,-.12) -- (\p,4.5);
\foreach \v/\txt in {0/{8W},1.12/{4W},2.56/{R},3.68/{T}} {
  \node[left] at (-.12,\v+.34) {$\txt$};
  \draw[black!45] (0,\v) rectangle (16,\v+.68);
}
\filldraw[draw=ink,fill=ink!14] (8,3.68) rectangle (14,4.36);
\filldraw[draw=teal,fill=teal!19] (5,2.56) rectangle (11,3.24);
\foreach \p in {1,...,15} {
  \draw[black!45] (\p,3.68) -- (\p,4.36);
  \draw[black!45] (\p,2.56) -- (\p,3.24);
}
\foreach \p in {0,2,...,16} \node[above,scale=.92] at (\p,4.42) {$\p$};
\filldraw[draw=teal,fill=teal!19] (4,1.12) rectangle (8,1.8);
\filldraw[draw=teal,fill=teal!19] (0,0) rectangle (8,.68);
\draw[black!60] (12,1.12) -- (12,1.8);
\node at (6,1.46) {$1$};
\node at (4,.34) {$0$};
\end{tikzpicture}
\caption{Windows in units of $W$ for $t=12$, $d=+$, and $j=3$.
The top two rows show $[8,14)$ at $T$ and $[5,11)$ at $R$.
The shaded cells below meet the second window and miss the first.
Thus $E_4=\{1\}$ and $E_8=\{0\}$.}\label{fig:window}
\end{figure}

\sub{Matching supporters.}
For $k\in E_4$ their signed cell difference from $T$ is
$j_k=2+d(\lfloor t/4\rfloor-k)\in\{1,2,3,4\}$. Indeed $-1\le j+i\le8$, so $d(\lfloor t/4\rfloor-k)$ ranges
from $-1$ to $2$. In units of $4W$, nonproper arrows cost at most 32. They contain one
of two fixed diagonal corners of $T$ and have $r_S<4W$ in a single cell. Proper arrows
contribute twice their count under \eqref{ratio}, now for a target that survived $4W$.

\sub{Other supporters.}
For $k\in E_8$, $|k-\lfloor t/8\rfloor|\le1$. The source label cell is $k-2$ for
positive and $k+2$ for negative sources. Proper crossings must agree with the sign, by
Lemma~\ref{witness}. Therefore only positive base sources can contribute proper
crossings here, and only for~$d=+$. Using two diagonal corners for nonproper arrows and
Lemma~\ref{extreme}(b) for retained proper ones, the cost in units of $8W$ is at most
\[
 Z=2P(\{(k-2,1):k\in E_8\})
 +\mathbf1_{d=+}\sum_{k\in E_8}\big[32+4(3+\lfloor t/8\rfloor-k)\big].
\]
Indeed the first term covers all positive nonproper sources. Negative nonproper sources
here are possible only for $d=+$ and are promoted, giving $2\cdot16$ per cell. A base
proper arrow has signed difference $2+\lfloor t/8\rfloor-k$ and carries two units.

\sub{A starting bound for the recursion.}
If $b=1$, $E_4$ and $E_8$ each have size at most one. New cells beyond the original
window come only from offsets $5,\ldots,4+j$, a run of at most four cells next to the
old window. A run of length at most four contiguous with the old window can enter at
most one new cell on each grid. For a surviving target one can therefore take
\[
 \beta_0(+,1)=\frac{3\theta_++1024}{\theta_+-80},\qquad
 \beta_0(-,1)=\frac{3\theta_-+640}{\theta_--128}.
\]
To check by descending induction, use the same bound $z$ for surviving targets at $4W$.
The upper bounds for $M/W$ in the two directions are respectively
\[
 3\theta_++4(32+20z)+8(96+16),\qquad
 3\theta_-+4(32+32z)+8\cdot64 .
\]
Each expression equals $\theta_d z$ at its displayed value. At the largest scales there
are no supporters. No value at $W=1$ is needed because promotions there are impossible.

\sub{Two refinements.}
For $l=1,2$, write $\beta_l(t,d,j,b)$ for the following upper bound on the same ratio,
suppressing unused arguments at level zero. It is given by
\begin{equation}\label{rec}
 h+\frac{8Z+4\displaystyle\sum_{k\in E_4}
 \big(32+2g_d(j_k)\beta_{l-1}(\lfloor t/4\rfloor,d,j_k,1)\big)}{\theta_d}.
\end{equation}
Every recursive call uses a surviving target because $s_T\le W<4W$. For clarity, the
$8Z$ term pays for the remaining nonmatching units
of size $8W$. A matching source of size $4W$ contributes at most two
units, which accounts for the factor two in front of $g_d$.
The preceding counts prove the recurrence. It uses no estimate on a source at the same scale as the query.

\subsection{Counting charges for the new assignment}
An edge with overlapping assigned intervals is exempt if one rectangle contains the
other and its interval strictly contains the other's interval in the same order.
\begin{lemma}[Total charge]\label{charge}
One unit per nonexempt edge with overlapping intervals can be split between its
endpoints so that each $T$ receives at most $3698.6s_T$ in total.
\end{lemma}
\begin{proof}
First specify the charges. For unequal lengths let $S$ have the larger interval. If $T$
contains a corner of $S$, charge $S$. Otherwise $S$ spans $T$ on some axis, and it
cannot span on both by the exemption. It therefore sends an arrow. A proper arrow or a
nonproper arrow of length ratio at least 16 is charged to $T$ if retained, and to $S$ at
a mark if omitted. A nonproper arrow of ratio $2,4,8$ is always charged to $T$.

At equal lengths, when there is a corner incidence, split the unit evenly among all such
incidences, charging the owner of each corner. There are at least two. If there is none,
the crossing is proper. With equal signs choose as source the unique member spanning the
other along the axis of the common sign. With opposite signs use the negative rectangle
as the horizontal source. Its label is larger by the shift rule, as required by
Lemma~\ref{witness}. Use the same rule for retained and omitted proper arrows.

Fix the rectangle being charged, now called $T$, and write
\[
 W=s_T,\quad q=\lfloor\ell_T/W\rfloor,\quad \sigma=\sigma_T,\quad i=q+2\sigma.
\]
Thus $I_T=[iW,(i+1)W)$. In the next two paragraphs all bucket coordinates use units of
$W/4$. The possible partners with interval strictly inside $I_T$ are covered by $D$, and
those with interval contained in $I_T$ by $B_0$, where
\[
 D=\{(4(i+a),2):a=-1,0,1\},\qquad
 B_0=D\cup\{(4i-8,4),(4i+8,2)\}.
\]
These are the five cells of Lemma~\ref{palette}. The larger partners of ratios $u=2,4,8$
have a unique slot cell per ratio, and two possible label cells, giving buckets
\[
 N_0=\bigcup_{u=2,4,8}
 \{(4u(\lfloor i/u\rfloor-2),4u),\ (4u(\lfloor i/u\rfloor+2),2u)\}.
\]

\sub{Corner and mark charges.}
The contribution at one corner in units of $W$, with extra full-cost buckets $E$, is bounded by
\[
 K(E)=\big(P(B_0\cup E)+P(D\cup E)\big)/8.
\]
Indeed equal-length incidences cost at most half each. All others considered here cost
at most one. The divisor also converts from units of $W/4$. The near nonproper arrows
cover at least one of the bottom-left and top-right corners, so all corner charges
together cost at most $2K(N_0)+2K(\varnothing)$.

Only positive base assignments have omitted arrows. The target of every omitted proper
arrow covers both source marks, so charge half at each. An equal-length partner must be
positive in this case by the tie rule. An omitted nonproper arrow charged at a mark has
partner size at most $W/16$. Put half its charge at that mark along with the proper
charges and pay the remaining half separately. All these far partners have labels in
$I_T$ expanded by $W/8$ on each side, a total of ten $W/8$-cells with $r\le W/16$. By
Lemma~\ref{local} their depth at either mark is at most $20W$. If $W<16$ this class is
empty. For the first half at each mark we may count all smaller partners and
all positive partners of the same length. Their combined depth bound
in units of $W$ is $P(D\cup\{(4i-8,4)\})/4$ at each mark.
The second half for the far partners costs at most $20/2$ per mark.
Thus the mark budget in units of $W$ is
\[
 \mathbf1_{\sigma=+}\left(P(D\cup\{(4i-8,4)\})/4+20\right).
\]

\sub{All remaining charges.}
At $2W$ the target survived. For $s_S\ge16W$ every retained arrow contributing here
qualified at $2W$, since $I_S$ contains $\ell_T+2\sigma W$. Indeed, on the $2W$ grid the
point is one cell from the cell of $\ell_T$, and the test allows either adjacent cell.
The same holds for sources of size $8W$ promoted with the matching sign. We only need
the proper ones here. Allow $2(\theta_++\theta_-)$ in total. If $2W>N$, the
corresponding sources do not exist.

For a larger proper source of size $uW$ the slot index is $\lfloor i/u\rfloor$. The
signed differences for the positive and negative signs are
\[
 j_u=2+\lfloor q/u\rfloor-\lfloor i/u\rfloor,\qquad 4-j_u.
\]
For $u>1$ both lie in $\{1,2,3\}$, so the sign determines the direction by
Lemma~\ref{witness}. For $u=1$ the equal-length rule allows the positive source only at
$j_1=0$ and the negative source at difference zero or four. In particular no positive
base proper source at difference four is used. Unit slots of scale one cannot conflict
properly since they imply equal labels.

Let $b_u=\mathbf1_{u>1}$ and $t_u=\lfloor q/u\rfloor$. The remaining proper cost in
units of $W$ is bounded by
\begin{align*}
 &\sum_{\substack{u\in\{1,2,4,8\}\\j_u\le3}}2u(j_u+1)\\
 &+\sum_{u\in\{1,2,4\}}u\big[
 \mathbf1_{j_u\le3}\,2(j_u+1)\beta_2(t_u,+,j_u,b_u)
 +16\beta_2(t_u,-,4-j_u,b_u)\big].
\end{align*}
The first line uses Lemma~\ref{extreme}(b) for retained bases.
For the second line apply \eqref{ratio} at $uW$. At $u=1$ the target
was assigned at that scale, while at $u>1$ it survived. This explains
the value of $b_u$. A term multiplied by a zero indicator is omitted. Empty source types
can only inflate this expression.

\sub{Finite calculation.}
Add the corner, mark, earlier-scale, and remaining proper costs above. Replacing $q$ by
$q+256$ translates the outer buckets by 1024 of their units, preserving all alignments.
At the first recursion level $t_u$ changes by a multiple of 64,
since $\beta_2$ is used only for $u\le4$. At the second it changes by a multiple of 16,
preserving the grids even for doubled $8$-cells. Hence checking $q=0,\ldots,255$ and
both signs exhausts the bound. For reproducibility, let $V(q,\sigma)$ be the sum just
specified.
The following loop uses rational arithmetic. The operator $P$ removes
duplicate cells before deleting strict subcells.
\begin{enumerate}[label=\arabic*.]
\item For each $q$ in a block and $\sigma\in\{+,-\}$ form $i,D,B_0,N_0$.
Start with $2K(N_0)+2K(\varnothing)$, the mark budget, and
$2(\theta_++\theta_-)$.
\item For $u=1,2,4,8$, add the term on the first line of the proper
cost when $j_u\le3$. For $u\le4$ add the second-line term using
\eqref{rec} twice. In the recursive calls recompute the sets $F_v,E_v$
with the new arguments, then use the displayed constants $\beta_0$.
\item Multiply by $\mathcal D=94\,537\,521\,000\,000$, the product
$(172-80)172^2(375-128)375^2$. Record the largest resulting integer
and its argument for each sign.
\end{enumerate}
\begin{center}\small
\begin{tabular}{@{}r rr rr@{}}
\toprule
&\multicolumn{2}{c}{$\sigma=+$}&\multicolumn{2}{c}{$\sigma=-$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Block & $q$ & $\max \mathcal D V$ & $q$ & $\max \mathcal D V$\\
\midrule
$0$--$63$    &12&349578711975744000&44&346036126795248000\\
$64$--$127$  &76&342628613262823936&112&349655349259632000\\
$128$--$191$ &140&349578711975744000&172&346036126795248000\\
$192$--$255$ &204&342628613262823936&240&349655349259632000\\
\bottomrule
\end{tabular}
\end{center}
Thus the largest value is
\[
 \frac{349655349259632000}{\mathcal D}
 =\frac{1\,371\,713\,858}{370\,875}<3698.6 .
\]
This is a maximum of upper estimates and need not be attained by a family.
\end{proof}

\section{From dyadic intervals to colors}\label{sec:split}
\subsection{A graph partition with two vertex costs}
For a finite simple graph $G=(V,E)$ let $e(X)$ count the edges induced by $X$.
We use the splitting argument of GKRR~\cite[Lemma 8]{GKRR},
which builds on the vertex weights of Grzesik et al.~\cite{Mad}.
We include the argument with a rational scale factor to justify the
running time when that factor varies from node to node.

\begin{lemma}\label{split}
Let $k$ be a positive integer, $H\ge1$ rational, and $b_0,b_1$ nonnegative rational
vertex costs with $b=b_0+b_1$. If $e(X)+\sum_{v\in X}b(v)\le H|X|$ for all $X\subseteq
V$, there is a partition $V=V_0\mathbin{\dot\cup} V_1$ satisfying
\[
 e(X)+\sum_{v\in X}b_i(v)\le (1/2+1/k)H|X|
 \qquad(i=0,1,\ X\subseteq V_i).
\]
It can be computed in $2^{O(k)}$ times a polynomial in the input bit length.
\end{lemma}
\begin{proof}
Set $D=H/k$, $\eta=1/(2k+1)$ and $M=2k(2k+1)$. For nonempty $V$ start with $p_v=1$.
While some positive-weight vertex has
\[
 L_v=b(v)+\sum_{u\sim v}\frac{p_v}{p_v+p_u}>D(k+1),
\]
multiply $p_v$ by $1-\eta$, setting it to zero just after its $M$th multiplication. Only
positive-weight vertices are tested.

The surviving set $P$ is nonempty. Otherwise consider the sum, over all updates, of
$\eta L_v$ for the updated vertex just before its multiplication. An edge $uv$
contributes at most the accumulated decrease of $\log(p_u+p_v)$ from multiplications,
using $-\log(1-x)\ge x$. The first reset only further decreases the log. Stop tracking
the edge just before the second reset, when the sum of weights is $(1-\eta)^M$. The edge
contributes at most
$\log 2 + M\log(1+1/(2k))\le 2k+2$. Each vertex cost contributes $2kb(v)$. The update thresholds would imply
\[
 2kD(k+1)|V|<2k\sum_{v\in V}b(v)+(2k+2)e(V)
 \le(2k+2)H|V| ,
\]
which is impossible.

Partition $V\setminus P$ recursively with its original costs, obtaining $U_0,U_1$, with
the empty graph handled directly. Write $c_i(v)=b_i(v)+|N_G(v)\cap U_i|$ for $v\in P$.
For an assignment $f:P\to\{0,1\}$ define
\[
 L_i(v)=c_i(v)+\sum_{\substack{u\sim v,\ u\in P\\ f(u)=i}}\frac{p_v}{p_v+p_u}.
\]
The sum of the two loads is $L_v\le D(k+1)$, since neighbors outside $P$ have final
weight zero. Start with $f$ identically zero. Whenever the current load exceeds
$D(k/2+1)$, switch that vertex. Its load falls by more than $D$. The nonnegative
potential
\[
 \sum_{v\in P}\frac{c_{f(v)}(v)}{p_v}
 +\sum_{\substack{uv\in E(G[P])\\ f(u)=f(v)}}\frac{1}{p_u+p_v}
\]
falls by more than $D/p_v\ge D$, as the affected terms sum to the load divided by $p_v$.
At termination combine each recursive part with the vertices sent to it. For a subset of
a part apply the recursive bound to its old vertices and add the loads of its new
vertices. Each internal edge between new vertices is paid once, and all edges from new
to old vertices are covered by the $c_i$.

There are at most $|V|$ nonempty recursive calls. Each makes at most $M|V|$
multiplications. Since $1/p_v\le e^{2k+1}$ on $P$, the initial potential divided by $D$
is at most
$e^{2k+1}((k+1)|V|+|E|/D)$ and $1/D\le k$. The powers of $1-\eta$ have exponents bounded
by $M$. The loads can be recomputed exactly as sums of polynomially many rationals of
polynomial bit length in $k$ and the input. These bounds prove the claim.
\end{proof}
\subsection{From slots to an ordinary coloring}
Use $A=3698.6$ from Lemma~\ref{charge} and $C=96$ from Lemma~\ref{palette}.
Set $B=596.3$ and $Q=A+B=4294.9$. Put all the nodes in the dyadic
tree on $[0,L)$ for the least power of two $L\ge\omega+2$, of height $h=\log_2L$. Only
the $\omega$ leaves from Lemma~\ref{palette} can be used. Set
\[
 k=100000(h+1),\qquad H_J=Q|J|(1+2/k)^t
\]
for a node $J$ at depth $t$. Thus a child has budget $(1/2+1/k)H_J$.

Each rectangle starts at its assigned node. Process the tree downward. Let $P$ be the
rectangles arriving from the parent and $b_J(R)$ the total charge to $R$ from pairs with
the other member starting at a node contained in $J$, including $J$ itself. Maintain
\begin{equation}\label{inv}
 e(X)+\sum_{R\in X} b_J(R)\le H_J|X| \qquad (X\subseteq P).
\end{equation}
Here $e$ counts all graph edges, including exempt pairs. Initially $P$ is empty.

Postpone each rectangle $T$ starting at $J$ that is contained in at least $B|J|$ members
of $P$. Add the other starters to $P$, giving $P'$. Replace $b_J$ by $b'_J$ counting
only strict descendants. For $X\subseteq P'$ set $Y=X\cap P$. Then
\[
 e(X)+\sum_{R\in X}b'_J(R)
 \le e(Y)+\sum_{R\in Y}b_J(R)+(A+B)|J|\,|X\setminus Y|.
\]
In fact, the fraction of a new edge charged to an old rectangle leaves that rectangle's
cost. Each new rectangle pays at most $A|J|$ for all its charges, including future ones.
An exempt edge incident with a new rectangle must have an old container, since equal
starting intervals are never exempt. Fewer than $B|J|$ old containers were allowed. This
proves the inequality and hence the updated invariant because $H_J\ge Q|J|$.

At an internal node the strict costs split into the two child costs, computed before
assigning any vertices. Lemma~\ref{split} gives \eqref{inv} for both children. At a leaf
costs vanish and
\[
 H_J\le Q\exp(2/100000)\le \frac{Q}{1-2/100000}<4295.
\]
Every nonempty induced subgraph has average degree less than $8590$. Repeatedly delete a
vertex of degree at most $8589$, then color in reverse order using $8590$ colors.
Distinct leaves use disjoint colors. Once admitted, each rectangle reaches exactly one
leaf. In particular, all old containers of a postponed rectangle reach slots of its
starting node.

\sub{Residual depth.}
At a point $p$ take the distinct inclusion-maximal starting intervals of postponed
rectangles through $p$. They are pairwise disjoint. Let $m$ be the sum of their lengths
and $z$ the number of postponed rectangles at $p$. By Lemma~\ref{palette}, $z\le Cm$.
Choose one such postponed rectangle per maximal interval. Its colored containers cover
$p$, and containers for different maximal intervals are distinct because their final
slots are disjoint. Thus $z+Bm\le\omega$, so
\[
 z\le\frac{C}{B+C}\omega=\frac{960}{6923}\omega.
\]
Use fresh colors and recompute all labels and assignments on each residual family.
Summing over the rounds bounds the number of colors by
\[
 8590\,\omega\sum_{i\ge0}(960/6923)^i
 =\frac{59\,468\,570}{5963}\,\omega <9973\,\omega .
\]
Taking the floor gives the claimed number of colors.

\sub{Construction time.}
For $n$ original rectangles, endpoint ranks and one representative per gap on each axis
suffice for every search, test and depth computation. Every cell, mark and endpoint
incidence can be computed by polynomially many scans. There are $O(n)$ tree nodes per
round, $k=O(\log(2n))$, and all $H_J$ have polynomial bit length. Lemma~\ref{split}
therefore takes deterministic polynomial time per node. There are $O(\log(2n))$ rounds.
Break ties by input order throughout. This completes the proof of
Theorem~\ref{thm:main}.

\section{Rounding with a weighted packing algorithm}\label{sec:ordinaryround}

We use a weighted packing algorithm to choose one color class at a time.
The weights favor rectangles belonging to large residual cliques.
Theorem~\ref{thm:round} uses two ways to find a heavy independent set.
For nonnegative rational weights, the packing oracle returns an
independent set of weight at least $1/\rho$ times the optimum.
As the residual clique number decreases, the guarantee from the
fractional coloring in Theorem~\ref{thm:frac} improves.

\sub{Point cliques.}
Take all points formed by pairing a left endpoint coordinate with a
bottom endpoint coordinate of the original input. Write $C_1,\ldots,C_m$
for the corresponding sets of rectangles containing these points, where
$1\le m\le n^2$. Keep these sets fixed. Write $z_j$ for the number of
remaining vertices in $C_j$. The residual clique number is
$w=\max_j z_j$, since the maximum left and bottom coordinates of any
clique give a common point. An independent set meets each $C_j$ at most
once.

\sub{Weighted averaging.}
Give the remaining vertices nonnegative rational weights $u_v$ of
total value $U$. Let $(\lambda_I)_I$ be a minimum fractional coloring
of the original graph, and write $u(I)$ for the weight of the remaining
vertices in $I$. Since $\sum_I\lambda_I u(I)
=\sum_v u_v\sum_{I\ni v}\lambda_I\ge U$ and
$\sum_I\lambda_I=\chif$, some class has weight at least $U/\chif$.
Thus the oracle returns weight at least $U/(\rho\chif)$.
We can clear denominators before
calling the oracle. When $w>0$, the same averaging argument applied to
the fractional coloring computed by Theorem~\ref{thm:frac} on the
remaining family gives a class of weight at least $U/(Kw)$, where
$K=8\ff$.

\subsection{The dependence on the packing ratio}\label{sec:round-ratio}
\begin{proof}[Proof of Theorem~\ref{thm:round}]
Fix $\rho$ as in the theorem. Choose a rational $r>1$ and a number
$\eta>0$ as specified below. Give each remaining vertex $v$ weight
$\sum_{j:v\in C_j}r^{z_j}$. Compute the two independent sets just
described, give the heavier one a fresh color, and remove it. At every
prefix, including the empty prefix, also try finishing the residual
family by Theorem~\ref{thm:main}. Return the shortest complete coloring
tried, including the one obtained by continuing until the family is empty.

At a nonempty step put
\[
 Z=\sum_j r^{z_j},\quad P=\log_r(Z/m),\quad D=\log_r m,\quad
 \alpha=\frac{1-1/r}{\log r},\quad L=\min\{\rho\chif,Kw\}.
\]
The inequalities $r^w\le Z\le mr^w$ give $P\le w\le P+D$.
The chosen class has weight at least $\sum_j z_jr^{z_j}/L$.
Since a hit decreases $z_j$ by one, $Z$ decreases by $1-1/r$ times
the weight of the class. Using $-\log(1-x)\ge x$ and then convexity
of $x\log x$, we obtain
\[
 P-P_{\rm next}
 \ge \frac{\alpha}{L}\frac{\sum_j z_jr^{z_j}}{Z}
 \ge \frac{\alpha P}{L}.
\]
Indeed, $\sum_j r^{z_j}\log(r^{z_j})\ge Z\log(Z/m)$.

Initially $P\le\omega\le\chif$. Using $L\le\rho\chif$ bounds $P$
after $s$ steps by $\chif\exp(-s\alpha/(\rho\chif))$.
Since $\rho<K$, after at most
$\lceil(\rho\chif/\alpha)\log(K/\rho)\rceil$ steps we have
$P\le\rho\chif/K$, unless the algorithm has already finished.

While $P>D/\eta$, we have $w\le(1+\eta)P$. Using $L\le Kw$ now
gives a decrease of at least $\alpha/(K(1+\eta))$ per step.
After at most $\lceil(1+\eta)\rho\chif/\alpha\rceil$ further steps,
$P\le D/\eta$, so $w\le(1+1/\eta)D$. Finishing at this prefix
uses, in total, at most
\[
 \frac{\rho}{\alpha}\left(1+\log\frac K\rho+\eta\right)\chif
 +2+9973(1+1/\eta)\frac{\log m}{\log r}
\]
colors. The two ceilings account for the additive $2$.

With $\rho$ fixed, $\alpha\to1$ as $r\downarrow1$. Choose $\eta>0$
small enough and then a rational $r>1$ close enough to one that the
coefficient of $\chif$ is at most $\rho(1+\log(K/\rho))+\eps$.
The remaining terms are $O_{\rho,\eps}(\log(2n))$ since $m\le n^2$.

Every remaining vertex belongs to a point clique and has positive weight.
Thus there are at most $n$ steps. For fixed $r$, the powers and sums
have polynomial bit length, since each exponent is at most $n$ and a
common denominator divides the $n$th power of the denominator of $r$.
Both class selection and completion take deterministic polynomial time.
Trying every prefix avoids having to compute $\chif$ or the two stopping
thresholds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:round-limit}]
Put $f(x)=x(1+\log(K/x))$. Given $\eps>0$, continuity at $2$ allows
us to fix $2<\rho<K$ with $f(\rho)<f(2)+\eps/2$.
Use the packing algorithm of Gajjala et al.~\cite[Theorem~1]{GKRR}
with accuracy parameter $\rho-2$, and apply Theorem~\ref{thm:round}
with slack $\eps/2$. Since
\[
 f(2)=2+2\log(K/2)=2+2\log(4\ff),
\]
the leading coefficient is at most $2+2\log(4\ff)+\eps$.
The choice of $\rho$ depends only on $\eps$, so the additive term
is $O_\eps(\log(2n))$.
\end{proof}

\subsection{An explicit additive term}\label{sec:round-explicit}
Theorem~\ref{thm:round} leaves the constant in the additive term
unspecified. To prove Corollary~\ref{cor:round-explicit}, we fix the
number of packing steps in advance and change the weights as the
number of remaining steps decreases.

\begin{proof}[Proof of Corollary~\ref{cor:round-explicit}]
For $n<4$, give each vertex a separate color. Assume $n\ge4$ and fix
$\rho=201/100$, using~\cite[Theorem~1]{GKRR} with accuracy parameter
$1/100$. Try every integer $t$ from $53$ through $53n$ and keep the
shortest complete coloring. In each trial put
\[
 h=t/53,\qquad q=1-\frac{1}{\rho h},\qquad \beta=2^{30}-1.
\]
Starting with the full family, perform up to $t$ packing steps.
With $s\ge1$ steps left, set $a=1+\beta q^{s-1}$. Give each remaining
vertex $v$ weight $\sum_{j:v\in C_j}a^{z_j-1}$. Color and remove the
independent set returned by the $\rho$-approximation. Stop if the
family becomes empty. Otherwise, after $t$ steps, finish with
Theorem~\ref{thm:main}.

Analyze the trial $t=\lceil53\chif\rceil$, which occurs because
$1\le\chif\le n$. In this trial $h\ge\chif$, so weighted averaging
guarantees that each chosen set collects at least a $1/(\rho h)$
fraction of the total vertex weight. Define
$\Phi_s=\sum_j(1+\beta q^s)^{z_j}$. A hit on a clique of size $z\ge1$
saves $(a-1)a^{z-1}$ relative to its contribution $a^z$ at the new
base. Since each clique is hit at most once, we obtain
\[
 \Phi_{s-1}^{\rm next}
 \le\sum_j a^{z_j}\left(1-\frac{(a-1)z_j}{a\rho h}\right)
 \le\sum_j\left(a-\frac{a-1}{\rho h}\right)^{z_j}
 =\Phi_s .
\]
The second inequality is Bernoulli's inequality. The equality follows
from $a-(a-1)/(\rho h)=1+\beta q^s$. Empty cliques contribute one
throughout.

Since $q^t\le e^{-t/(\rho h)}=e^{-5300/201}$, the residual depth $w'$
after $t$ steps satisfies
\[
 2^{30w'}\le\Phi_0\le n^2(1+\beta q^t)^\omega,\qquad
 w'\le\frac{2\log n+2^{30}e^{-5300/201}\omega}{30\log 2}.
\]
If the trial finishes early, take $w'=0$. Using $\log 2>0.6931$ and
$e^{5300/201}>2.8\cdot10^{11}$, the total number of colors is at most
\[
 t+9973w'
 <53\chif+1+1.84\omega+959.27\log n
 <55\chif+960\log n .
\]
The last inequality uses $\omega\le\chif$ and $0.73\log n>1$ for
$n\ge4$. The numerical estimates follow by summing the first five
terms of $2\sum_{k\ge0}3^{-2k-1}/(2k+1)$ and terms $0$ through $40$
of the exponential series, respectively. There are $O(n)$ trials
of $O(n)$ steps each. All weights are rational with polynomial bit
length, since the numerator and denominator of $q$ have $O(\log n)$
bits and all exponents are $O(n)$. This gives deterministic polynomial
running time.
\end{proof}

\section*{Formal verification and acknowledgments}
The \href{https://github.com/aniket-basu-roy/coloring-rectangles-lean/tree/bd36a924481dc50afc0fbb19a821658514f3bddc}{companion formalization}
at GitHub commit~\href{https://github.com/aniket-basu-roy/coloring-rectangles-lean/commit/bd36a924481dc50afc0fbb19a821658514f3bddc}{\texttt{bd36a924481d}}
uses Lean and Mathlib~4.37.1. The PDF checksum in the repository
identifies the earlier draft with the same theorem statements.
The registered Palomar record
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-25-000038&version=1}{PALOMAR-2026-12-25-000038, version~1}
documents the \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51620368123}{Comparator run}, which verified two statements in the namespace
\texttt{ColoringRectanglesPaper}. Both allow real endpoints and any
integer upper bound $w\ge0$ on clique size. With $w=\omega$,
\href{https://github.com/aniket-basu-roy/coloring-rectangles-lean/blob/bd36a924481dc50afc0fbb19a821658514f3bddc/Solution.lean#L24}{\texttt{fractional}} gives the existence part of Theorem~\ref{thm:frac},
with cost at most $6\ff\omega$, rational weights, exact coverage,
and at most $n(n+1)$ classes. The declaration \href{https://github.com/aniket-basu-roy/coloring-rectangles-lean/blob/bd36a924481dc50afc0fbb19a821658514f3bddc/Solution.lean#L62}{\texttt{ordinary}} gives a proper
coloring with at most $\lfloor 59\,468\,570\,\omega/5963\rfloor$ colors
as in Theorem~\ref{thm:main}. Its proof uses exact existential bisection
and verifies the geometric estimates of Lemma~\ref{charge} and all
512 residue cases. A separate Python calculation agrees in every case.

In the namespace \texttt{RectRound}, \texttt{duration\_bound} proves
Lemma~\ref{duration}, \texttt{theorem1\_rational} uses the finite
tight-rate argument of Appendix~\ref{app:finite}, and
\texttt{theorem1\_graph} gives $\chif\le6\ff\omega$.

For the $8\ff\omega$ construction, the code checks rational solver replies.
The theorem \texttt{LP.verified\_reduction} proves success given feasible rates
with a common denominator at most $2^{n^2}$ per request. There are at
most $n$ requests with $n$ variables and at most $2n^2+4n$ rows each.
For successful runs the development verifies independence, exact coverage,
cost, and bit bounds for the returned weights.

The declarations \texttt{theorem3\_exists}, \texttt{corollary4\_exists},
and \texttt{corollary5\_exists} prove the numerical existence bounds in
Theorem~\ref{thm:round} and Corollaries~\ref{cor:round-limit}
and~\ref{cor:round-explicit}. The algorithmic reductions in
Section~\ref{sec:ordinaryround} assume the stated weighted packing
guarantees. The formalization omits general LP and packing solvers
and does not verify polynomial running times.

\sub{Use of artificial intelligence.}
The author used OpenAI's ChatGPT and Codex extensively to develop and
check arguments, search the literature, prepare the manuscript, and
write and test the Lean and Python code.

\appendix
\section{A finite proof of the tight-rate assertion}\label{app:finite}
Here we prove the tight-rate assertion of Section~\ref{sec:tight}
without Brouwer's theorem. Let the current family have $m\ge1$ members.
For each index $i$, let $\mathcal Q_i$ consist of all sets
\[
 A_i(y)=\{j:R_j\cap L_{R_i}(y)\ne\varnothing\},\qquad y\in Y_{R_i}.
\]
Each collection is finite and every $A\in\mathcal Q_i$ contains $i$.
These are the only properties needed below.

\sub{A cubical lemma.}
Let $N$ be a positive integer. Suppose each grid vertex
$v\in\{0,\ldots,N\}^m$ carries bits $g_1(v),\ldots,g_m(v)$.
Assume $g_i(v)=1$ when $v_i=0$ and $g_i(v)=0$ when $v_i=N$.
Some unit cube has vertices exhibiting both values of each bit.
This is a form of the cubical Sperner lemma of Kuhn~\cite{Kuhn}.
See also Ivanov~\cite[\S9 and Theorem~A.2.4]{Ivanov}.
We give the parity proof for completeness.

Work modulo two. A grid face is a product of unit intervals and grid
vertices. For a function $F$ on faces, let $dF(C)$ be the sum of $F$
over the facets of $C$, with the empty sum at a vertex. Then $d^2F=0$,
since every codimension-two face occurs twice. Let $v(C)$ be the
componentwise least vertex of $C$. Put $F_0=1$ on vertices and zero
on all other faces. For $1\le k\le m$, define
\[
 G_k(C)=g_k(v(C))F_{k-1}(C),\qquad F_k=dG_k.
\]
Each $F_k$ vanishes outside dimension $k$ and satisfies $dF_k=0$,
including $k=0$ since an edge has two endpoints.

If $F_k(C)=1$, some facet has $F_{k-1}=1$. Induction gives both
values of bits $1,\ldots,k-1$ on that facet. If bit $k$ were constant
on $C$, then $F_k(C)$ would be that constant times $dF_{k-1}(C)=0$.
Thus all first $k$ bits vary on $C$.

Sum $F_k$ over the unit $k$-cubes of $[0,N]^k\times\{0\}^{m-k}$.
Interior facets cancel. On each boundary facet perpendicular to axis
$i<k$, bit $i$ is constant, so $F_{k-1}$ vanishes there. On the upper
boundary perpendicular to axis $k$, the factor $g_k$ is zero. The
lower boundary contributes exactly the analogous sum for $k-1$.
The initial sum is one at the origin. Hence the sum for $k=m$ is
one, proving the lemma.

\sub{Approximation on the grid.}
Set $g_i(v)=1$ precisely if $v_i=0$, or if $v_i<N$ and
$\sum_{j\in A}v_j<N$ for some $A\in\mathcal Q_i$.
Apply the lemma and write $u$ for the least vertex of the resulting
cube. Put $x_i=u_i/N$. At a vertex where bit $i$ is zero, every
$A\in\mathcal Q_i$ has sum at least $N$. This holds also when
$v_i=N$, since $i\in A$. Passing to $u$ decreases the sum by at most
$|A|\le m$. Consequently,
\[
 \sum_{j\in A} x_j\ge 1-m/N\qquad(i=1,\ldots,m,\ A\in\mathcal Q_i).
\]
If $x_i>0$, then at a vertex where bit $i$ is one the alternative
$v_i=0$ is impossible. Some $A\in\mathcal Q_i$ therefore satisfies
$\sum_{j\in A}x_j\le1$ already at $u$ after scaling.

\sub{Removing the slack.}
For each $i$ record either $x_i=0$ or one witnessing upper inequality
$\sum_{j\in A}x_j\le1$. A single pattern occurs for arbitrarily large
$N$, since there are only finitely many patterns. Fix it. Impose its
constraints, $0\le x_i\le1$, and the lower bounds above with $1/N$
replaced by a parameter $\delta$.

Eliminate the $x_i$ successively by Fourier--Motzkin elimination.
At each step retain the inequalities independent of the eliminated
variable and compare every lower bound on that variable with every
upper bound. All right-hand sides remain rational affine functions of
$\delta$. The resulting finitely many weak inequalities in $\delta$
hold for arbitrarily small positive values and hence at zero.
Back-substitution at zero gives rational coordinates by choosing a
rational number between the largest lower bound and the smallest
upper bound at each step. The box constraints ensure both bounds exist.
Every positive coordinate has a recorded upper inequality, which is now
tight by the corresponding lower bound. This proves the assertion.

\begingroup
\renewcommand{\bibfont}{\fontsize{9.5}{10.85}\selectfont}
\setlength{\bibsep}{2.2pt}

\endgroup

\begin{thebibliography}{99}
\bibitem{Ajwani} D. Ajwani, R. Gajjala, R. Raman, and S. Ray.
Counterexamples to Wegner's conjecture for rectangles.
Preprint, 9 July 2026. \axref{2606.17854v2}.

\bibitem{Anon} Anonymous (pseudonym \texttt{optimal-method-8634}).
Piercing and packing axis-parallel rectangles via interior depth.
Anonymath preprint, 14 December 2026.
\href{https://anonymath.ai/papers/7VFFEWYRSZ79}{\nolinkurl{anonymath:7VFFEWYRSZ79v1}}.

\bibitem{AG} E. Asplund and B. Gr\"unbaum.
On a coloring problem. \emph{Math. Scand.} 8 (1960), 181--188.
\doi{10.7146/math.scand.a-10607}.

\bibitem{Bal} A. K. Bal.
A 64-rectangle counterexample to Wegner's conjecture and LP gaps up to $5/2$.
Preprint, 14 July 2026. \axref{2607.11318v2}.

\bibitem{Chal} P. Chalermsook.
Coloring and maximum independent set of rectangles.
In \emph{APPROX/RANDOM 2011}, LNCS 6845, 123--134. Springer, 2011.

\bibitem{CV} P. Chalermsook and D. Vaz.
A note on fractional coloring and the integrality gap of LP for maximum
weight independent set. \emph{Electron. Notes Discrete Math.} 55 (2016),
113--116. \doi{10.1016/j.endm.2016.10.029}.

\bibitem{CW} P. Chalermsook and B. Walczak.
Coloring and maximum weight independent set of rectangles.
In \emph{Proc. 32nd ACM--SIAM Symposium on Discrete Algorithms},
860--868. SIAM, 2021. \doi{10.1137/1.9781611976465.54}.

\bibitem{M} S. Faghfoor Maghrebi.
First-Fit uses fewer than $(3+2\sqrt{2})\omega$ colors on nonempty
interval graphs. Preprint, 21 December 2026. \axref{2612.35875v1}.

\bibitem{GKRR} R. Gajjala, A. Khan, R. Raman, and S. Ray.
A $(2+\varepsilon)$-approximation for weighted rectangle packing and
a linear bound for coloring rectangles. Hexagon preprint, 14 December
2026. \hexref{2612.01383v2}. Title as in the PDF.

\bibitem{GRR} R. Gajjala, R. Raman, and S. Ray.
A $(2+\varepsilon)$-approximation for maximum weight independent set of
rectangles. Hexagon preprint, 12 December 2026. \hexref{2612.01383v1}.
First version of~\cite{GKRR}.

\bibitem{Galvez} W. G\'alvez, A. Khan, M. Mari, T. M\"omke, M. R. Pittu,
and A. Wiese.
A $(2+\varepsilon)$-approximation algorithm for maximum independent set
of rectangles. \emph{ACM Trans. Algorithms} 22(4) (2026).
\doi{10.1145/3820880}.

\bibitem{GS} S. Govindarajan and T. M. Sreesankar.
Constant-factor approximation algorithms for piercing axis-parallel rectangles.
Preprint, 19 December 2026. \axref{2612.31996v1}.

\bibitem{Mad} A. Grzesik, L. Kopfov\'a, G. Kucheriya, B. Li, and M. Prorok.
Proof of the mad conjecture and its coloring applications.
Preprint, 3 October 2026. \axref{2610.04645}.

\bibitem{Hen} C. Hendler.
\emph{Schranken f\"ur F\"arbungs- und Cliquen\"uberdeckungszahl
geometrisch repr\"asentierbarer Graphen}.
Master's thesis, Freie Universit\"at Berlin, 1998.

\bibitem{Ivanov} N. V. Ivanov.
Cubes and cubical chains and cochains in combinatorial topology.
Preprint, 24 December 2020. \axref{2012.13104}.

\bibitem{Jansen} K. Jansen.
Approximate strong separation with application in fractional graph
coloring and preemptive scheduling.
\emph{Theoret. Comput. Sci.} 302 (2003), 239--256.
\doi{10.1016/S0304-3975(02)00829-0}.

\bibitem{Keller} C. Keller.
A lower bound for $(p,2)$ and a tight $(p,q)$-theorem for axis-parallel
rectangles. Hexagon preprint, 18 December 2026. \hexref{2612.03824v1}.

\bibitem{KZ} C. Keller and S. Zerbib.
A tight $(p,2)$-theorem for axis-parallel boxes.
Hexagon preprint, 18 December 2026. \hexref{2612.03695v1}.

\bibitem{KB} S. Kisfaludi-Bak.
A PTAS for maximum-weight independent set of rectangles.
Hexagon preprint, 24 December 2026. \hexref{2612.07260v1}.

\bibitem{Ko} A. Kostochka.
Coloring intersection graphs of geometric figures with a given clique number.
In J. Pach (ed.), \emph{Towards a Theory of Geometric Graphs},
Contemp. Math. 342, 127--138. American Mathematical Society, 2004.

\bibitem{Kuhn} H. W. Kuhn.
Some combinatorial lemmas in topology.
\emph{IBM J. Res. Develop.} 4 (1960), 518--524.

\bibitem{FF} N. S. Narayanaswamy and R. Subhash Babu.
A note on First-Fit coloring of interval graphs.
\emph{Order} 25 (2008), 49--53.
\doi{10.1007/s11083-008-9076-6}.

\bibitem{PRV} S. V. Pemmaraju, R. Raman, and K. Varadarajan.
Max-coloring and online coloring with bandwidths on interval graphs.
\emph{ACM Trans. Algorithms} 7(3) (2011), 35:1--35:21.
\doi{10.1145/1978782.1978790}.

\bibitem{Schrijver} A. Schrijver.
\emph{Theory of Linear and Integer Programming}. Wiley, 1986.

\bibitem{WY} Y.-F. Wu and W.-S. Yao.
Horizontal contacts and a lower bound of $35/13$ for piercing
triangle-free families of rectangles.
Hexagon preprint, 19 December 2026. \hexref{2612.04225v1}.

\bibitem{Z} S. Zerbib.
A linear bound for piercing axis-parallel rectangles.
Hexagon preprint, 16 December 2026. \hexref{2612.01301v2}. Also \axref{2612.25000v1}.
\end{thebibliography}
\end{document}